\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[margin=28mm]{geometry}
\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\EE}{\mathbb E}
\newcommand{\cE}{\mathcal E}
\newcommand{\cB}{\mathcal B}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}

\title{Sharp entropic uncertainty inequality for several quadratures}
\author{P. Lian}
\date{}
\hypersetup{
 pdftitle={Sharp entropic uncertainty inequality for several quadratures},
 pdfauthor={ P. Lian}
}

\begin{document}
\maketitle

\begin{abstract}
We determine the sharp lower bounds for positively weighted sums of
single-mode quadrature entropies over finite-energy states and
characterize all minimizers. The proof combines covariance optimization
with an exact stochastic entropy-dissipation identity. A rigidity
argument in Bargmann space shows that every minimizer is a pure Gaussian
state. As special cases, we prove the entropic uncertainty conjectures
of Kechrimparis and Weigert for three canonical observables and
regularly spaced quadratures. We also give a pure Gaussian counterexample
to a conjectured bound of Hertz and Cerf for arbitrary quadratures.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Let $Qf(x)=xf(x)$ and $Pf(x)=-\ii f'(x)$ be the position and momentum
operators on $L^2(\RR)$, with $\hbar=1$. A quadrature is a real linear
combination of $Q$ and $P$. For a probability density $p$ on $\RR$,
its differential entropy is
\[
 h(p)=-\int_\RR p(x)\ln p(x)\dd x,
\]
whenever the integral exists. 
If $p$ is the measurement density of a quadrature $R$ in a state with
density operator $\rho$, we write $h_\rho(R)=h(p)$. The sharp
position--momentum entropic uncertainty relation
\citep{Beckner1975,BBM1975} reads
\[
 h_\rho(Q)+h_\rho(P)\geq\ln(\pi e).
\]

For several quadratures, summing the pairwise inequalities in general does not
give the sharp bound, since their equality conditions may be incompatible.
Sharp bounds for canonical triples and regularly spaced quadratures
were conjectured by \citet{KW2014,KW2018}; with some special cases proved in \citep{ChenLian2022}.
For regular polygons, the variational argument in the review
\citep{HertzCerf2019} identifies the vacuum as a critical point
but assumes its global minimality.

For a nonzero row vector $\boldsymbol{\ell}=(\ell_Q,\ell_P)\in\RR^2$,
let $R_{\boldsymbol{\ell}}$ be the self-adjoint closure of
$\ell_QQ+\ell_PP$ on the Schwartz space. 
Given directions $\boldsymbol{\ell}_1,\ldots,\boldsymbol{\ell}_m$
and weights $\omega_1,\ldots,\omega_m>0$, put
$\omega=\sum_{j=1}^m\omega_j$ and define
\[
 \mathcal S(\rho)
 =\sum_{j=1}^m\omega_jh_\rho(R_{\boldsymbol{\ell}_j}).
\]
We seek the infimum of $\mathcal S$ over density operators with
finite mean oscillator energy, $\Tr(\rho\mathcal N)<\infty$,
where $\mathcal N=(Q^2+P^2-I)/2$ is the number operator and $I$
is the identity. The covariance matrices of pure Gaussian states
are precisely the real symmetric positive definite $2\times2$
matrices $\Gamma$ with $\det\Gamma=1/4$.

The Gaussian optimization underlying our sharp constant is a classical
rank-one Brascamp--Lieb problem
\citep{Lieb1990,BCCT2008,CarlenCorderoErausquin2009}.
The essential step is to show that no non-Gaussian state has a smaller
entropy sum.
The quantum Brascamp--Lieb framework \citep{BertaSutterWalter2023}
and the bosonic entropy-difference theorem
\citep{DePalmaTrevisan2024} provide related inequalities involving
the input von Neumann entropy. However, with the normalization $\omega=2$, the
pure-state specialization of the latter does not reach our sharp constant. We obtain the sharp state-independent bound
and all equality cases through an exact entropy-deficit identity.

\begin{theorem}\label{thm:main}
Let $m\geq3$ and let
$\boldsymbol{\ell}_1,\ldots,\boldsymbol{\ell}_m$
be pairwise nonparallel. Suppose that the positive weights
satisfy the strict balance condition
\[
 \max_{1\leq j\leq m}\omega_j<\frac \omega 2.
\]
Then every density operator $\rho$ with
$\Tr(\rho\mathcal N)<\infty$ satisfies
\begin{equation}\label{eq:gaussian-minimum}
 \mathcal S(\rho)\geq C_*:=
 \frac12
 \min_{\substack{\Gamma=\Gamma^\top >0\\\det\Gamma=1/4}}
 \sum_{j=1}^m \omega_j
 \ln\bigl(2\pi e\,\boldsymbol{\ell}_j
                    \Gamma\boldsymbol{\ell}_j^\top \bigr).
\end{equation}
The minimum  is attained at a unique matrix $\Gamma_*$,
characterized by
\[
 \sum_{j=1}^m
 \frac{\omega_j\boldsymbol{\ell}_j^\top \boldsymbol{\ell}_j}
      {\boldsymbol{\ell}_j\Gamma_*\boldsymbol{\ell}_j^\top }
 =\frac \omega 2\Gamma_*^{-1},
 \qquad
 \det\Gamma_*=\frac14.
\]
Equality holds precisely for pure Gaussian states with covariance
$\Gamma_*$ and arbitrary mean.
\end{theorem}

We first apply a symplectic transformation that sends the centered
Gaussian minimizer to the vacuum.
The Euler equation for $\Gamma_*$ implies that the unit row vectors
$\boldsymbol v_j\in\RR^2$ in the transformed quadrature directions
satisfy the weighted tight-frame identity
\[
 \sum_{j=1}^m\omega_j\boldsymbol v_j^\top\boldsymbol v_j
 =\frac{\omega}{2}I_2,
\]
where $I_2$ is the $2\times2$ identity matrix.
For these normalized quadratures, every coherent state has entropy
sum $\frac{\omega}{2}\ln(\pi e)$.

The frame relation cancels the variance terms in the
Gisin--Percival entropy drift \citep{GisinPercival1992},
leaving a nonnegative dissipation given by a weighted sum of
current variances.
Integrating the drift gives the exact entropy-deficit identity in
Theorem~\ref{thm:deficit}. More precisely, for every finite-energy pure state,
the entropy excess over the coherent-state value is 
the time integral of the expected dissipation.
For at least three pairwise nonparallel directions, a rigidity
argument in Bargmann space shows that this integral vanishes only
for coherent states in the normalized coordinates.
In the original coordinates, these are precisely the pure Gaussian
states with covariance $\Gamma_*$.

Entropy concavity extends the bound to mixed states.
In a spectral decomposition of an equality state, every eigenvector
with positive eigenvalue must itself be a Gaussian minimizer.
Since any two such minimizers have nonzero overlap, the spectral
decomposition can contain only one nonzero term.
Thus every minimizing state is pure.

For the remaining weight regimes, write
$d_{ij}=|\det(\boldsymbol{\ell}_i,\boldsymbol{\ell}_j)|$
for $i\ne j$.

\begin{theorem}\label{thm:boundary}
Let $m\geq3$, let
$\boldsymbol{\ell}_1,\ldots,\boldsymbol{\ell}_m$
be pairwise nonparallel, and let $\omega_1,\ldots,\omega_m>0$.
If $\omega_k\geq\omega/2$ for some $k$, then
\[
 \inf_\rho\mathcal S(\rho)
 =
 \begin{cases}
 \displaystyle
 \sum_{j\ne k}\omega_j\ln(\pi e\,d_{kj}),
     & \omega_k=\omega/2,\\[6pt]
 -\infty,
     & \omega_k>\omega/2,
 \end{cases}
\]
where the infimum is over density operators satisfying
$\Tr(\rho\mathcal N)<\infty$.
When $\omega_k=\omega/2$, the infimum is not attained
but is approached by a sequence of squeezed pure Gaussian states.
\end{theorem}

For three directions with strictly balanced weights,
Corollary~\ref{cor:triple} gives explicit formulas for the minimizing
covariance and the sharp constant.
As special cases, we prove the three-observable conjecture of
\citet[Sec.~VI]{KW2014} and the regular-polygon conjecture of
\citet[Eq.~(72)]{KW2018} on the finite-energy domain.
The latter is also Conjecture~4 of \citet{HertzCerf2019}.
We disprove their Conjecture~3 by a pure Gaussian counterexample
involving only three quadratures.

The rest of this paper is organized as follows. Section~\ref{sec:preliminaries} introduces the operator and covariance
conventions and states the entropy-continuity result. 
 The covariance minimization and  the symplectic
normalization are studied in Section~\ref{sec:geometry}. Section~\ref{sec:dissipation} proves the deficit identity
and its equality characterization. In Section~\ref{sec:classification},
we prove the main theorems and treat parallel directions and boundary
weights. Section~\ref{sec:constants} gives explicit constants,
settles the stated conjectures, and compares our bound
with the Brascamp--Lieb inequalities.
The entropy estimates and continuity
proof are put in Appendix~\ref{sec:analysis}.

\section{Preliminaries}\label{sec:preliminaries}

\subsection{Operators and the energy space}

The inner product on $L^2(\RR)$ is linear in the second argument.
We write $D(A)$ for the domain of an operator $A$ and
$\|\cdot\|_2$ for the $L^2(\RR)$ norm.
The annihilation operator
\[
 a=\frac{Q+\ii P}{\sqrt2}
\]
has adjoint $a^*$, and the number operator is $\mathcal N=a^*a$.
Its form domain is
\[
 \Sigma=D((\mathcal N+I)^{1/2})=D(Q)\cap D(P).
\]
For $f\in\Sigma$, set $\cE(f)=\|af\|_2^2$ and equip $\Sigma$
with the norm
\[
 \|f\|_\Sigma^2=\|f\|_2^2+\cE(f).
\]
The position and momentum forms satisfy
\begin{equation}\label{eq:energy-form}
 \|Qf\|_2^2+\|Pf\|_2^2
 =2\cE(f)+\|f\|_2^2.
\end{equation}

Let $\varphi_n$, $n\geq0$, be the normalized Hermite functions.
They form an orthonormal basis of $L^2(\RR)$, with
\[
 \varphi_0(x)=\pi^{-1/4}e^{-x^2/2},
 \qquad
 \mathcal N\varphi_n=n\varphi_n.
\]
The lowering relations are $a\varphi_0=0$ and
\[
 a\varphi_n=\sqrt n\,\varphi_{n-1},
 \qquad n\geq1.
\]
Thus, for the Hermite expansion
$f=\sum_{n\geq0}\langle\varphi_n,f\rangle\varphi_n$ of $f\in\Sigma$,
\[
 \begin{aligned}
 \cE(f)
 &=\sum_{n\geq0}n|\langle\varphi_n,f\rangle|^2,\\
 \|f\|_\Sigma^2
 &=\sum_{n\geq0}(n+1)|\langle\varphi_n,f\rangle|^2.
 \end{aligned}
\]
In particular, the partial Hermite sums converge to $f$ in $\Sigma$.

For $\theta\in\RR$, the oscillator rotation
$U_\theta=e^{-\ii\theta\mathcal N}$ preserves $\Sigma$ and $\cE$.
The corresponding unit quadrature is
\[
 R_\theta=U_\theta^*QU_\theta
 =Q\cos\theta+P\sin\theta.
\]
Its measurement density in a normalized pure state $f$ is
$|U_\theta f|^2$.
For pure states, we use the abbreviations
$h_f(R)=h_{|f\rangle\langle f|}(R)$ and
$\mathcal S(f)=\mathcal S(|f\rangle\langle f|)$.

\subsection{Covariance and Gaussian states}

For a self-adjoint operator $A$ and a normalized vector $f\in D(A)$,
write $\langle A\rangle_f=\langle f,Af\rangle$.
If $A,B$ are self-adjoint and $f\in D(A)\cap D(B)$, define
\[
 \begin{aligned}
 \Var_f(A)
 &=\|(A-\langle A\rangle_f)f\|_2^2,\\
 \Cov_f(A,B)
 &=\operatorname{Re}
   \langle(A-\langle A\rangle_f)f,
          (B-\langle B\rangle_f)f\rangle.
 \end{aligned}
\]
Set $\boldsymbol X=(Q,P)^\top$, with $X_1=Q$ and $X_2=P$.
The covariance matrix of $f\in\Sigma$ is
\[
 \Gamma_{rs}(f)=\Cov_f(X_r,X_s),
 \qquad r,s\in\{1,2\}.
\]

For a finite-energy density operator $\rho$, choose a spectral
decomposition
$\rho=\sum_k\pi_k|f_k\rangle\langle f_k|$
over its positive eigenvalues $\pi_k$.
The vectors $f_k$ are orthonormal and belong to $\Sigma$.
Set $\bar x_r=\sum_k\pi_k\langle X_r\rangle_{f_k}$.
The mixed-state covariance matrix is defined in the quadratic-form
sense by
\[
 \Gamma_{rs}(\rho)
 =\operatorname{Re}\sum_k\pi_k
   \langle(X_r-\bar x_r)f_k,(X_s-\bar x_s)f_k\rangle.
\]

For $\alpha\in\CC$, the normalized coherent wavefunction is
\[
 g_\alpha
 =e^{-|\alpha|^2/2}
  \sum_{n\geq0}\frac{\alpha^n}{\sqrt{n!}}\varphi_n.
\]
Its covariance and mean are
\[
 \begin{aligned}
 \Gamma(g_\alpha)&=\frac12I_2,\\
 \bigl(\langle Q\rangle_{g_\alpha},
       \langle P\rangle_{g_\alpha}\bigr)
 &=\sqrt2\bigl(\operatorname{Re}\alpha,
              \operatorname{Im}\alpha\bigr).
 \end{aligned}
\]
For every $\theta\in\RR$,
\[
 h_{g_\alpha}(R_\theta)=\frac12\ln(\pi e).
\]

General pure Gaussian states are obtained from coherent states
by metaplectic transformations.
To fix our convention, let
\[
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
A real $2\times2$ matrix $T$ is symplectic if $T^\top JT=J$.
In dimension two, this is equivalent to $\det T=1$, so
$\operatorname{Sp}(2,\RR)=\operatorname{SL}(2,\RR)$.

The metaplectic representation realizes the double cover
$\operatorname{Mp}(2,\RR)$ of $\operatorname{Sp}(2,\RR)$
by unitary operators on $L^2(\RR)$.
For each symplectic matrix $T$, choose one of its two metaplectic
lifts $\mathcal U_T$; the other is $-\mathcal U_T$.
For $T=(t_{rs})_{r,s=1}^2$ with $t_{12}\ne0$, a lift is given
on Schwartz functions by
\[
 (\mathcal U_Tf)(x)
 =\frac{e^{-\ii\pi\operatorname{sgn}(t_{12})/4}}
        {\sqrt{2\pi|t_{12}|}}
  \int_\RR
  \exp\!\left(
    \frac{\ii}{2t_{12}}
    (t_{22}x^2-2xy+t_{11}y^2)
  \right)f(y)\dd y.
\]
Lifts of general symplectic matrices are obtained by composition.
These operators preserve the Schwartz space, and our convention is
\[
 \mathcal U_T^*\boldsymbol X\mathcal U_T=T\boldsymbol X
\]
on that space.
For the construction, see \citet[Sec.~2.2]{Dias2024Metaplectic}.

Let $\|\cdot\|_{\mathrm{op}}$ denote the Euclidean operator norm.
The conjugation identity gives, for Schwartz functions $f$,
\[
 \|Q\mathcal U_Tf\|_2^2+\|P\mathcal U_Tf\|_2^2
 \leq
 \|T\|_{\mathrm{op}}^2
 \bigl(\|Qf\|_2^2+\|Pf\|_2^2\bigr).
\]
Approximating $f\in\Sigma$ by finite Hermite sums and using the
closedness of $Q$ and $P$ shows that $\mathcal U_Tf\in\Sigma$.
Applying the same argument to $\mathcal U_T^{-1}$ yields
\[
 \mathcal U_T\Sigma=\Sigma.
\]

On Schwartz functions, the quadrature operators satisfy
\[
 R_{\boldsymbol{\ell}}\mathcal U_T
 =\mathcal U_TR_{\boldsymbol{\ell}T}.
\]
The Schwartz space is dense in the domains of both quadratures
with respect to their graph norms, where the graph norm of $R$ is
$(\|f\|_2^2+\|Rf\|_2^2)^{1/2}$.
Since $\mathcal U_T$ maps the Schwartz space onto itself,
passing to the closures gives the same identity for the
self-adjoint quadratures.
Their spectral measures are therefore unitarily equivalent.
In particular, for normalized $f\in\Sigma$,
\[
 h_{\mathcal U_Tf}(R_{\boldsymbol{\ell}})
 =h_f(R_{\boldsymbol{\ell}T}).
\]

Every pure Gaussian wavefunction has the form
$\mathcal U_Tg_\alpha$, up to a constant phase, for some
$T\in\operatorname{SL}(2,\RR)$ and $\alpha\in\CC$.
Its covariance is
\[
 \Gamma(\mathcal U_Tg_\alpha)=\frac12TT^\top.
\]

\subsection{Entropy continuity}

The following continuity result will be used to pass from finite
Hermite sums to finite-energy states.

\begin{proposition}\label{prop:entropy-continuity}
For every finite-energy density operator $\rho$ and every nonzero
$\boldsymbol{\ell}\in\RR^2$, the entropy
$h_\rho(R_{\boldsymbol{\ell}})$ is finite.
If normalized vectors $f_n\in\Sigma$ satisfy
\[
 f_n\longrightarrow f\quad\text{in }L^2(\RR),
 \qquad
 \sup_n\cE(f_n)<\infty,
\]
then $f\in\Sigma$, $\|f\|_2=1$, and
\[
 h_{f_n}(R_{\boldsymbol{\ell}})
 \longrightarrow h_f(R_{\boldsymbol{\ell}})
\]
for every nonzero $\boldsymbol{\ell}\in\RR^2$.
\end{proposition}

The density estimates and the proof are given in
Appendix~\ref{sec:analysis}.

\section{Covariance minimization and symplectic normalization}
\label{sec:geometry}
In this section, we  minimize the entropy sum over pure Gaussian states.
The Euler equation for the minimizing covariance yields a weighted
tight frame after a symplectic change of variables.
This is the normalization needed for the entropy comparison.

With $M=2\Gamma$, the covariance constraint becomes $\det M=1$.
Define
\[
 \Phi(M)=\sum_{j=1}^m
 \omega_j\ln(\boldsymbol{\ell}_jM\boldsymbol{\ell}_j^\top)
\]
on real symmetric positive definite $2\times2$ matrices.
The Gaussian minimum in \eqref{eq:gaussian-minimum} is then
\[
 C_*=\frac{\omega}{2}\ln(\pi e)
 +\frac12
 \min_{\substack{M=M^\top>0\\\det M=1}}\Phi(M).
\]

\begin{lemma}[Covariance normalization]\label{lem:normalization}
Under the assumptions of Theorem~\ref{thm:main}, $\Phi$ has a unique
minimizer $M_*$  on the
set of positive definite matrices with determinant one.
Define
\[
T=M_*^{1/2},\qquad
\lambda_j=(\boldsymbol{\ell}_jM_*\boldsymbol{\ell}_j^\top )^{1/2},\qquad
\boldsymbol v_j=\frac{\boldsymbol{\ell}_jT}{\lambda_j}.
\]
Then the $\boldsymbol v_j$ are unit row vectors satisfying
\begin{equation}\label{eq:frame}
 \sum_{j=1}^m\omega_j\boldsymbol v_j^\top\boldsymbol v_j
 =\frac{\omega}{2}I_2.
\end{equation}
\end{lemma}
\begin{proof}
We first show that the sublevel sets of $\Phi$ are compact.
Since the determinant is fixed, failure of compactness would give
a sequence $(M_n)$ for which $\Phi(M_n)$ is bounded above and the
largest eigenvalue tends to infinity.
Write the eigenvalues as
\[
 e^{r_n},\qquad e^{-r_n},
 \qquad r_n\longrightarrow\infty.
\]
After passing to a subsequence, we may assume that the contracting
eigendirections converge.

At most one of the pairwise nonparallel directions
$\boldsymbol{\ell}_j$ lies in the limiting contracting direction.
Let $\omega_0$ be its weight, or set $\omega_0=0$ if there is no such
direction.
For every other index $j$, the component of $\boldsymbol{\ell}_j$
in the expanding eigendirection is bounded away from zero.
Hence, for all sufficiently large $n$,
\[
 \boldsymbol{\ell}_jM_n\boldsymbol{\ell}_j^\top
 \geq c_j e^{r_n}
\]
with $c_j>0$ independent of $n$.
For the exceptional direction, if present, the smallest eigenvalue
gives
\[
 \boldsymbol{\ell}_jM_n\boldsymbol{\ell}_j^\top
 \geq |\boldsymbol{\ell}_j|^2e^{-r_n}.
\]
Consequently,
\[
 \Phi(M_n)\geq(\omega-2\omega_0)r_n+O(1).
\]
The strict balance condition gives $\omega_0<\omega/2$, so the
right-hand side tends to infinity, a contradiction.
The sublevel sets are therefore compact, and continuity of $\Phi$
gives a minimizer.

For uniqueness, let $M_0$ and $M_1$ be distinct admissible matrices
and put
\[
 A=\log(M_0^{-1/2}M_1M_0^{-1/2}).
\]
Then $A$ is symmetric, traceless and nonzero.
The geodesic
\[
 M(t)=M_0^{1/2}e^{tA}M_0^{1/2},
 \qquad 0\leq t\leq1,
\]
joins $M_0$ to $M_1$ and remains in the constraint set.
The eigenvalues of $A$ are $\sigma$ and $-\sigma$ for some
$\sigma\ne0$.
In an eigenbasis of $A$, each logarithmic term in $\Phi(M(t))$
has the form
\[
 \ln\bigl(c e^{\sigma t}+d e^{-\sigma t}\bigr),
 \qquad c,d\geq0,\quad c+d>0.
\]
This function is convex, and strictly convex unless $c=0$ or $d=0$.
The exceptional cases occur precisely when the transformed direction
lies on an eigendirection of $A$.

The transformed directions remain pairwise nonparallel because
$M_0^{1/2}$ is invertible.
Since there are at least three of them, at least one lies on neither
eigendirection of $A$.
All weights are positive, so $\Phi(M(t))$ is strictly convex.
Thus two distinct minimizers cannot exist.

For a symmetric variation $H$, differentiation gives
\[
 \begin{aligned}
 D\Phi(M)[H]
 &=
 \Tr\left(
   \left[
   \sum_{j=1}^m
   \frac{\omega_j\boldsymbol{\ell}_j^\top\boldsymbol{\ell}_j}
        {\boldsymbol{\ell}_jM\boldsymbol{\ell}_j^\top}
   \right]H
 \right),\\
 D(\ln\det M)[H]
 &=\Tr(M^{-1}H).
 \end{aligned}
\]
The Lagrange multiplier equation at $M_*$ is therefore
\[
 \sum_{j=1}^m
 \frac{\omega_j\boldsymbol{\ell}_j^\top\boldsymbol{\ell}_j}
      {\boldsymbol{\ell}_jM_*\boldsymbol{\ell}_j^\top}
 =\tau M_*^{-1}
\]
for some $\tau\in\RR$.
Multiplying by $M_*$ and taking the trace gives $\omega=2\tau$.
Hence
\[
 \sum_{j=1}^m
 \frac{\omega_j\boldsymbol{\ell}_j^\top\boldsymbol{\ell}_j}
      {\boldsymbol{\ell}_jM_*\boldsymbol{\ell}_j^\top}
 =\frac{\omega}{2}M_*^{-1}.
\]

Since $TT^\top=M_*$, the definitions give
\[
 |\boldsymbol v_j|^2
 =\frac{\boldsymbol{\ell}_jM_*\boldsymbol{\ell}_j^\top}
        {\lambda_j^2}
 =1.
\]
Multiplying the Euler equation on the left and right by $T$ yields
\[
 \sum_{j=1}^m\omega_j
 \frac{T\boldsymbol{\ell}_j^\top\boldsymbol{\ell}_jT}
      {\lambda_j^2}
 =\frac{\omega}{2}I_2,
\]
which is \eqref{eq:frame}.
\end{proof}

The minimizing Gaussian covariance is $\Gamma_*=M_*/2$.
Since $\det T=1$, the matrix $T$ is symplectic.
Choose $\theta_j\in\RR$ so that
\[
 \boldsymbol v_j=(\cos\theta_j,\sin\theta_j).
\]
Let $f\in\Sigma$ be normalized and write $f=\mathcal U_Tu$.
Then $u\in\Sigma$ and $\|u\|_2=1$.
Using $\boldsymbol{\ell}_jT=\lambda_j\boldsymbol v_j$,
metaplectic covariance and the entropy scaling law give
\[
 h_f(R_{\boldsymbol{\ell}_j})
 =h_u(R_{\theta_j})+\ln\lambda_j.
\]
Summing with the weights $\omega_j$, we obtain
\begin{equation}\label{eq:normalized-entropy}
 \mathcal S(f)
 =\sum_{j=1}^m\omega_jh_u(R_{\theta_j})
  +\frac12\Phi(M_*).
\end{equation}
By the formula for $C_*$, the desired pure-state inequality is
equivalent to
\[
 \sum_{j=1}^m\omega_jh_u(R_{\theta_j})
 \geq\frac{\omega}{2}\ln(\pi e)
\]
for normalized $u\in\Sigma$, with the unit directions satisfying
\eqref{eq:frame}.
\section{Entropy dissipation and equality}\label{sec:dissipation}

Fix unit directions $\boldsymbol v_j=(\cos\theta_j,\sin\theta_j)$
and positive weights $\omega_j$ satisfying \eqref{eq:frame}.
We express the entropy deficit relative to the coherent-state value
$\frac{\omega}{2}\ln(\pi e)$ as an integral of nonnegative dissipation.
The identity is first proved for finite Hermite expansions.
A Bargmann representation of the one-time distributions then extends
it to $\Sigma$ and permits the analysis of equality.
Only the equality characterization requires three distinct projective
directions.

\subsection{Entropy drift for finite Hermite expansions}\label{sec:finite-diffusion}

For a nonnegative integer $L$, let $\mathcal H_L$ be the span of
$\varphi_0,\ldots,\varphi_L$, and let $\Pi_L$ be the orthogonal
projection onto $\mathcal H_L$. For every $f\in\Sigma$,
\[
 \|f-\Pi_Lf\|_\Sigma^2
 =\sum_{n>L}(n+1)|\langle\varphi_n,f\rangle|^2
 \longrightarrow0.
\]
For normalized $f\in\Sigma$, we also have $\|\Pi_Lf\|_2\to1$.
Thus the normalized truncations
\begin{equation}\label{eq:Hermite-truncation}
f_L=\frac{\Pi_Lf}{\|\Pi_Lf\|_2}
\end{equation}
are defined for all sufficiently large $L$ and converge to $f$ in
$\Sigma$. Proposition~\ref{prop:entropy-continuity} gives
\[
h_{f_L}(R_\theta)\longrightarrow h_{f}(R_\theta)
\]
for every $\theta$.

Fix $L$ and set $a_L=a|_{\mathcal H_L}$ and
$\mathcal N_L=\mathcal N|_{\mathcal H_L}$. The adjoint of $a_L$ in $\mathcal H_L$ is
$a_L^*=\Pi_La^*|_{\mathcal H_L}$.
Writing $I_L$ for the identity on $\mathcal H_L$, we have
\[
 a_L^*a_L=\mathcal N_L,\qquad a_L^*\mathcal N_La_L=\mathcal N_L(\mathcal N_L-I_L).
\]
The measurement densities and variances below refer to the original
operators $Q$ and $P$ on $L^2(\RR)$.

For normalized $f\in\Sigma$, write
$\langle a\rangle_f=\langle f,af\rangle$ and define the centered energy by
\[
\begin{split}
\nu(f)
&=\|(a-\langle a\rangle_{f})f\|_2^2
 =\cE(f)-|\langle a\rangle_{f}|^2\\
&=\frac12\bigl(\Var_f(Q)+\Var_f(P)-1\bigr).
\end{split}
\]

Let $B_1,B_2$ be independent real Brownian motions, set
$Z=(B_1+\ii B_2)/\sqrt2$, and write $\EE$ for expectation.
Thus $dZ\,d\overline Z=dt$ and $(dZ)^2=0$.
For normalized $f\in\mathcal H_L$, consider the Gisin--Percival equation
\citep{GisinPercival1992,Parthasarathy2017,Gough2018}
\begin{equation}\label{eq:GP}
 \begin{split}
 d\psi_t={}&\left(-\frac{\mathcal N_L}2+\overline\alpha_t a_L
                    -\frac{|\alpha_t|^2}{2}\right)\psi_t\,dt
                  +(a_L-\alpha_t)\psi_t\,dZ,\\
 &\psi_0=f,\qquad
 \alpha_t=\langle a\rangle_{\psi_t}.
 \end{split}
\end{equation}
An It\^o calculation shows that the solution remains on the unit sphere
of $\mathcal H_L$. Since the coefficients are locally Lipschitz and
the sphere is compact, the solution is global and pathwise unique.

For the rank-one projection
$\rho_t=|\psi_t\rangle\langle\psi_t|$, It\^o's formula gives
\begin{equation}\label{eq:rho-sde}
 \begin{split}
 d\rho_t={}&\mathcal L_L(\rho_t)\,dt
 +(a_L-\alpha_t)\rho_t\,dZ
 +\rho_t(a_L^*-\overline\alpha_t)\,d\overline Z,\\
 \mathcal L_L(\rho)={}&a_L\rho a_L^*
                  -\tfrac12(\mathcal N_L\rho+\rho \mathcal N_L).
 \end{split}
\end{equation}
Here $\mathcal L_L$ is the finite-dimensional Lindblad generator.
The expectation of the energy satisfies
\[
\EE\,\cE(\psi_t)=e^{-t}\cE(f).
\]
The stochastic integrals are square integrable on bounded time
intervals, since their coefficients are bounded on the unit sphere.

For a normalized $u$ in the Sobolev space $H^1(\RR)$, define its
density and probability current by
\[
 p_u=|u|^2,\qquad \mathcal J_u=\operatorname{Im}(\overline u\,u').
\]
Since $\langle P\rangle_u=\int_\RR\mathcal J_u\dd x$, the current
variance is
\[
 V(u)=\int_{p_u>0}\frac{\mathcal J_u^2}{p_u}\dd x
            -\langle P\rangle_u^2.
\]
It is the variance of the velocity $\mathcal J_u/p_u$ with respect to
$p_u\dd x$.
The integrals are finite because
$\mathcal J_u^2/p_u\leq|u'|^2$ on $\{p_u>0\}$ and the weak derivative $u'$ vanishes almost everywhere on $\{u=0\}$.
For a density of the form $p=p_u$, define its Fisher information by
\[
 \mathcal I(p)=\int_{p>0}\frac{(p')^2}{p}\dd x
\]
Decomposing $\overline u\,u'$ into real and imaginary parts gives
\[
 \Var_u(P)=\frac14\mathcal I(p_u)+V(u).
\]

\begin{lemma}[Entropy drift]\label{lem:drift}
For every $\theta\in\RR$ and $0\leq t_0<\infty$,
\[
 \EE h_{\psi_{t_0}}(R_\theta)-h_{f}(R_\theta)
 =\int_0^{t_0}\EE\left[
 \frac{\Var_{\psi_t}(R_{\theta+\pi/2})
             -\Var_{\psi_t}(R_\theta)}2
             -V(U_\theta \psi_t)\right]\dd t.
\]
\end{lemma}
\begin{proof}
We first take $\theta=0$.
For $\psi\in\mathcal H_L$, one has
$a_L\psi=a\psi$ and $\mathcal N_L\psi=\mathcal N\psi$. Hence the
diagonal part of the drift in \eqref{eq:rho-sde} is
\[
 |a\psi|^2-\operatorname{Re}(\overline\psi \mathcal N\psi)
 =\frac14(|\psi|^2)''+\frac12(x|\psi|^2)'.
\]
Set
\[
 p_t(x)=|\psi_t(x)|^2,\qquad
 \sigma_t(x)=\bigl((a-\alpha_t)\psi_t\bigr)(x)
                          \overline{\psi_t(x)}.
\]
The diagonal equation is
\[
 dp_t=\left(\tfrac14p_t''+\tfrac12(xp_t)'\right)dt
          +\sigma_t\,dZ+\overline{\sigma_t}\,d\overline Z.
\]
Its quadratic variation at $x$ is $2|\sigma_t(x)|^2dt$.
For $\varepsilon>0$, regularize the entropy by
\[
 \begin{aligned}
 \vartheta_\varepsilon(y)=-(y+\varepsilon)\ln(y+\varepsilon)
                          +\varepsilon\ln\varepsilon, \qquad
 H^{(\varepsilon)}(\psi)=\int_\RR
                     \vartheta_\varepsilon(|\psi|^2)\dd x.
 \end{aligned}
\]
Apply It\^o's formula on a bounded spatial interval and then let
the interval increase to $\RR$.
On the unit sphere of $\mathcal H_L$, the wavefunctions and their
derivatives are bounded by a fixed polynomial times a Gaussian.
For fixed $\varepsilon$, these bounds justify stochastic Fubini
and integration by parts; the martingale term has zero expectation.
Suppressing the time variable and writing $p=|\psi|^2$, we obtain
the drift
\[
 \frac14\int_\RR\frac{(p')^2}{p+\varepsilon}\dd x-\frac12
 +\frac\varepsilon2\int_\RR\ln(1+p/\varepsilon)\dd x
 -\int_\RR|(a-\langle a\rangle_{\psi})\psi|^2
                  \frac p{p+\varepsilon}\dd x.
\]
In the transport term, integration by parts uses the primitive
$p-\varepsilon\ln(1+p/\varepsilon)$ of $p/(p+\varepsilon)$.

The estimates
\[
 \frac{(p')^2}{p+\varepsilon}\leq4|\psi'|^2,\qquad
 0\leq\varepsilon\ln(1+p/\varepsilon)\leq p,\qquad
 0\leq\frac p{p+\varepsilon}\leq1
\]
give uniform integrable bounds for the drift terms.
On $\{p=0\}$, both $\psi$ and $\psi'$ vanish almost everywhere,
so $(a-\langle a\rangle_\psi)\psi$ also vanishes there.
The last integral therefore converges to
$\|(a-\langle a\rangle_\psi)\psi\|_2^2$ as $\varepsilon\downarrow0$.
For each fixed upper bound $K_\infty$ on $p$, we also have
$|\vartheta_\varepsilon(p)|\leq C_{K_\infty}\sqrt p$,
uniformly for $0<\varepsilon\leq1$.
Together with the Gaussian bounds on $\mathcal H_L$, this permits
dominated convergence in space, time and expectation.
The unregularized drift is
\[
 \frac14\mathcal I(p)-\frac12-\nu(\psi).
\]
Using the kinetic-energy decomposition and the variance formula for $\nu$, this becomes 
$\frac12(\Var_\psi(P)-\Var_\psi(Q))-V(\psi)$.
For general $\theta$, use
\[
 U_\theta aU_\theta^*=e^{\ii\theta}a,\qquad
 \langle a\rangle_{U_\theta\psi}=e^{-\ii\theta}\langle a\rangle_{\psi}.
\]
These identities also hold on $\mathcal H_L$.
The process $U_\theta\psi_t$ satisfies \eqref{eq:GP} with initial
state $U_\theta f$ and noise $e^{\ii\theta}Z$, which is again standard complex
Brownian motion. The formula for general $\theta$ follows from the case $\theta=0$.
\end{proof}

For normalized $u\in\Sigma$, define the dissipation by
\begin{equation}\label{eq:dissipation}
 \mathcal D(u)=\sum_j\omega_jV(U_{\theta_j}u).
\end{equation}

For each covariance matrix, by the frame identity \eqref{eq:frame}, the weighted sums of variances in the chosen
directions and their perpendiculars are both
$\omega(\Var_{\psi_t}(Q)+\Var_{\psi_t}(P))/2$.
Summing the drift identity  in Lemma~\ref{lem:drift}  gives
\[
 \sum_j\omega_jh_{f}(R_{\theta_j})
 -\EE\sum_j\omega_jh_{\psi_{t_0}}(R_{\theta_j})
 =\int_0^{t_0}\EE \mathcal D(\psi_t)\dd t.
\]
The operator inequality
$I-|\varphi_0\rangle\langle\varphi_0|\leq\mathcal N$ and the exponential energy decay
imply that the distance of $\psi_t$ from the phase orbit of $\varphi_0$
tends to zero in probability.
At fixed $L$, quadrature entropy is continuous, bounded and phase
invariant on the unit sphere of $\mathcal H_L$.
Hence its expectation tends to
$h_{\varphi_0}(R_\theta)=\tfrac12\ln(\pi e)$.
Letting $t_0\to\infty$, we obtain
\begin{equation}\label{eq:finite-deficit}
 \sum_j\omega_jh_{f}(R_{\theta_j})-\frac \omega 2\ln(\pi e)
 =\int_0^\infty\EE \mathcal D(\psi_t)\dd t.
\end{equation}

Entropy continuity (Proposition~\ref{prop:entropy-continuity}) extends the lower bound in \eqref{eq:finite-deficit}
to every normalized $f\in\Sigma$. To determine equality, we need the
integral identity itself, together with its positive-time states.

\subsection{The Bargmann representation}

At a fixed time, the law of the diffusion can be expressed by a linear
kernel in Bargmann space. Unlike the finite-dimensional stochastic
equation, this kernel acts directly on arbitrary $L^2$ data.

Let $\mu$ be the Gaussian probability measure on $\CC$ given by
$\dd\mu(z)=\pi^{-1}e^{-|z|^2}\dd^2z$, where $\dd^2z$ is planar Lebesgue
measure. The Bargmann--Fock space $\mathcal F^2$ consists of the entire
functions square integrable against $\mu$; its norm is denoted by
$\|\cdot\|_{\mathcal F^2}$. The Bargmann transform $\cB$ is the unitary
map determined by
\[
 (\cB\varphi_n)(\zeta)=\frac{\zeta^n}{\sqrt{n!}}.
\]
Under this transform, $a$ becomes $\partial_\zeta$ and
$\mathcal N$ becomes $\zeta\partial_\zeta$.
For $t>0$, set
\[
 r_t=e^{-t/2},\qquad s_t=\sqrt{1-e^{-t}}.
\]
Define $K_t(z)$ by
\begin{equation}\label{eq:Bargmann-kernel}
 \bigl(\cB(K_t(z)f)\bigr)(\zeta)=F(r_t\zeta+s_tz),
 \qquad F=\cB f.
\end{equation}

\begin{lemma}\label{lem:kernel}
For every $t>0$, $z\in\CC$ and nonnegative integer $k$, the operator
$K_t(z)$ is bounded from $L^2(\RR)$ to $D(\mathcal N^k)$ with its graph norm.
For each $f\in L^2(\RR)$, the map $(t,z)\mapsto K_t(z)f$ is continuous
in each such norm, and is holomorphic in $z$ for fixed $t$.
If $f\ne0$, then $K_t(z)f\ne0$. Moreover,
\begin{equation}\label{eq:kernel-moments}
 \int_\CC\|K_t(z)f\|_2^2\dd\mu(z)=\|f\|_2^2,\qquad
 \int_\CC\|aK_t(z)f\|_2^2\dd\mu(z)=e^{-t}\|af\|_2^2,
\end{equation}
where the second identity assumes $f\in\Sigma$.
\end{lemma}
\begin{proof}
For $0<\eta<1$ and $b\in\CC$, Gaussian integration of the evaluation
bound gives
\[
 \|F(\eta\zeta+b)\|_{\mathcal F^2}^2
 \leq\frac{e^{|b|^2/(1-\eta^2)}}{1-\eta^2}
                   \|F\|_{\mathcal F^2}^2.
\]
Let $C_{\eta,b}$ denote the composition operator
$F(\zeta)\mapsto F(\eta\zeta+b)$. Fix $\eta$ with $r_t<\eta<1$.
In the Bargmann representation the kernel factors as
\[
 \cB K_t(z)\cB^{-1}
   =(\cB\eta^{\mathcal N}\cB^{-1})C_{r_t/\eta,s_tz}.
\]
The operator $\mathcal N^k\eta^{\mathcal N}$ is bounded.
Choosing the same $\eta$ in a neighborhood of any fixed positive time
gives graph-norm bounds locally uniform in $(t,z)$.
Approximation by finite Hermite expansions then gives joint continuity
and holomorphy in these norms.
If $K_t(z)f=0$, then $F(r_t\zeta+s_tz)=0$ for every $\zeta$.
Since $r_t>0$, the affine map is onto $\CC$, so $F=0$.

For the first identity in \eqref{eq:kernel-moments}, integrate
$|F(r_t\zeta+s_tz)|^2$ against $\dd\mu(\zeta)\dd\mu(z)$ and use the change
of variables
\[
 (\zeta,z)\longmapsto(r_t\zeta+s_tz,-s_t\zeta+r_tz).
\]
It preserves the product Gaussian measure. Differentiating with respect
to $\zeta$ introduces the factor $r_t$; the same calculation applied to
$F'$ proves the second identity.
\end{proof}

For normalized $f$, set
\[
 q_t(z)=\|K_t(z)f\|_2^2>0,\qquad
 u_{t,z}=\frac{K_t(z)f}{\sqrt{q_t(z)}}.
\]
By \eqref{eq:kernel-moments}, $q_t$ is a probability density with
respect to $\mu$, and $u_{t,z}$ is normalized.
Both depend on the initial vector $f$.
For $f\in\mathcal H_L$, the Bargmann function is a polynomial of degree
at most $L$, so $u_{t,z}$ also belongs to $\mathcal H_L$.

\begin{lemma}\label{lem:unravelling}
Let $f\in\mathcal H_L$ be normalized.
For every $t>0$ and every bounded, phase-invariant Borel function
$\mathcal G$ on the unit sphere of $\mathcal H_L$, we have
\[
 \EE\mathcal G(\psi_t)
 =\int_\CC q_t(z)\mathcal G(u_{t,z})\dd\mu(z).
\]
\end{lemma}
\begin{proof}
Since $\mathcal G$ is phase invariant, it suffices to identify the
law of the rank-one projection.
Under a reference probability measure $\mathbb P_{\mathrm{ref}}$, let
$Z_{\mathrm{ref}}$ be standard complex Brownian motion and solve
\[
 d\chi_t=-\tfrac12\mathcal N_L\chi_t\,dt+a_L\chi_t\,dZ_{\mathrm{ref}},
 \qquad \chi_0=f.
\]
Define
\[
 \Xi_t=\int_0^t e^{-\tau/2}\,dZ_{\mathrm{ref}}(\tau).
\]
Then
\[
 \chi_t=r_t^{\mathcal N_L}e^{a_L\Xi_t}f.
\]
Indeed, $r_t^{\mathcal N_L}a_L=r_t^{-1}a_Lr_t^{\mathcal N_L}$ and $(d\Xi_t)^2=0$.
Both factors are invertible on $\mathcal H_L$, so $\chi_t\ne0$.
Set
\[
 \mathcal M_t=\|\chi_t\|_2^2,\qquad
 \widehat\rho_t=\frac{|\chi_t\rangle\langle\chi_t|}{\mathcal M_t},
 \qquad \widehat\alpha_t=\Tr(a_L\widehat\rho_t).
\]
It\^o's formula gives
\[
 \frac{d\mathcal M_t}{\mathcal M_t}
 =\widehat\alpha_t\,dZ_{\mathrm{ref}}
  +\overline{\widehat\alpha_t}\,d\overline Z_{\mathrm{ref}},
 \qquad |\widehat\alpha_t|^2\leq L.
\]
The bound on $\widehat\alpha_t$ verifies Novikov's condition on every
finite time interval. Thus $\mathcal M_t$ is a true martingale, with
$\EE_{\mathrm{ref}}\mathcal M_t=1$, where
$\EE_{\mathrm{ref}}$ denotes reference expectation. For fixed $t_0$,
$d\mathbb P_{t_0}=\mathcal M_{t_0}\,d\mathbb P_{\mathrm{ref}}$ therefore defines
a probability measure. On $[0,t_0]$, Girsanov's theorem makes
\[
 dZ=dZ_{\mathrm{ref}}-\overline{\widehat\alpha_t}\,dt
\]
standard complex Brownian motion under $\mathbb P_{t_0}$.
The reference drift of $\widehat\rho_t$ is
$\mathcal L_L(\widehat\rho_t)$ plus
\[
 2|\widehat\alpha_t|^2\widehat\rho_t
 -\overline{\widehat\alpha_t}a_L\widehat\rho_t
 -\widehat\alpha_t\widehat\rho_ta_L^*.
\]
Substituting
$dZ_{\mathrm{ref}}=dZ+\overline{\widehat\alpha_t}\,dt$
cancels these extra drift terms, so $\widehat\rho_t$ satisfies
\eqref{eq:rho-sde} under $\mathbb P_{t_0}$.
The coefficients are locally Lipschitz on the finite-dimensional
real space of Hermitian matrices.
Both processes remain in the compact set of rank-one projections;
pathwise uniqueness therefore gives uniqueness in law.
Thus $\widehat\rho_t$ under $\mathbb P_{t_0}$ and $\rho_t$ have the
same distribution for $0\leq t\leq t_0$.

Under $\mathbb P_{\mathrm{ref}}$, the variable $\Xi_t/s_t$ has law $\mu$.
For $\Xi_t=s_tz$, the Bargmann representation of $\chi_t$ is
$F(r_t\zeta+s_tz)$, so $\mathcal M_t=q_t(z)$.
Let $\mathcal A_t$ denote the Brownian filtration. The martingale
identity $\EE_{\mathrm{ref}}[\mathcal M_{t_0}\mid\mathcal A_t]=\mathcal M_t$
gives
\[
 \begin{aligned}
 \EE_{\mathbb P_{t_0}}\mathcal G
   \left(\frac{\chi_t}{\sqrt{\mathcal M_t}}\right)
 &=\EE_{\mathrm{ref}}\left[
   \mathcal M_t\mathcal G
   \left(\frac{\chi_t}{\sqrt{\mathcal M_t}}\right)\right]\\
 &=\int_\CC q_t(z)\mathcal G(u_{t,z})\dd\mu(z).
 \end{aligned}
\]
The equality of the projection laws proves the lemma.
\end{proof}

\subsection{The finite-energy deficit identity}

We now pass to the limit in the kernel representation of
\eqref{eq:finite-deficit}.
We use the following continuity and energy estimate.

\begin{lemma}[Continuity of the dissipation]\label{lem:dissipation}
The functional $V$ is continuous on normalized functions in $H^1(\RR)$
with respect to the $H^1$ norm. The dissipation
$\mathcal D$ in \eqref{eq:dissipation} is continuous on normalized vectors
in $\Sigma$ with respect to the form norm. Moreover,
\[
 0\leq \mathcal D(u)\leq2\omega \nu(u)\leq2\omega \cE(u).
\]
\end{lemma}
\begin{proof}
Define $\operatorname{ph}(u)=\overline u/|u|$ on $\{u\ne0\}$
and set it equal to zero elsewhere.
Suppose that $u_n\to u$ in $H^1$.
From any subsequence we may extract a further subsequence converging
pointwise almost everywhere. Along this subsequence,
\[
 \begin{split}
 &\|\operatorname{Im}(\operatorname{ph}(u_n)u_n')
       -\operatorname{Im}(\operatorname{ph}(u)u')\|_2\\
 &\qquad\leq\|u_n'-u'\|_2
       +\|(\operatorname{ph}(u_n)-\operatorname{ph}(u))u'\|_2
       \longrightarrow0.
 \end{split}
\]
For the second term, dominated convergence applies because the phase
factors converge on $\{u\ne0\}$, while $u'=0$ almost everywhere on
$\{u=0\}$.
The subsequence argument gives convergence for the full sequence.
Since
\[
 \int_{p_u>0}\frac{\mathcal J_u^2}{p_u}\dd x
 =\|\operatorname{Im}(\operatorname{ph}(u)u')\|_2^2
\]
and the momentum mean is continuous in $H^1$, $V$ is continuous.

For $g=(a-\langle a\rangle_{u})u$,
\[
 \operatorname{Im}(\overline u g)
   =\frac{\mathcal J_u-\langle P\rangle_u p_u}{\sqrt2}.
\]
Therefore
\[
 V(u)=2\int_{p_u>0}
       \frac{[\operatorname{Im}(\overline u g)]^2}{p_u}\dd x
       \leq2\|g\|_2^2=2\nu(u).
\]
Each rotation $U_\theta$ is continuous on $\Sigma$ and preserves $\nu$.
The continuity of $\mathcal D$ and the stated bounds follow by summing
over the chosen directions.
\end{proof}

\begin{theorem}\label{thm:deficit}
For every normalized $f\in\Sigma$,
\begin{equation}\label{eq:deficit}
 \sum_j\omega_jh_{f}(R_{\theta_j})-\frac \omega 2\ln(\pi e)
 =\int_0^\infty\int_\CC
          q_t(z)\mathcal D(u_{t,z})\dd\mu(z)\dd t.
\end{equation}
The integral is finite and nonnegative.
\end{theorem}
\begin{proof}
For $f\in\mathcal H_L$, the identity follows from applying Lemma~\ref{lem:unravelling} to
$\mathcal D$, which is bounded and phase invariant on the
finite-dimensional unit sphere, and using \eqref{eq:finite-deficit}.
For normalized $f\in\Sigma$, take the truncations $f_L$ from
\eqref{eq:Hermite-truncation} with $L$ sufficiently large, and denote the associated kernel weights and states by
$q_{t,L}$ and $u_{t,z,L}$.
For every $t>0$ and $z\in\CC$,
Lemma~\ref{lem:kernel} gives
\[
 q_{t,L}(z)\to q_t(z)>0,\qquad
 u_{t,z,L}\to u_{t,z}\quad\hbox{in }\Sigma.
\]
The dissipation integrands converge pointwise by Lemma~\ref{lem:dissipation}.

For fixed $t$, the second identity in \eqref{eq:kernel-moments} applied
to $f_L-f$, gives
\[
 \int_\CC\|aK_t(z)(f_L-f)\|_2^2\dd\mu(z)
     =e^{-t}\|a(f_L-f)\|_2^2\longrightarrow0.
\]
Thus $aK_t(\cdot)f_L\to aK_t(\cdot)f$ in
$L^2(d\mu;L^2(\RR))$.
Their squared norms $\|aK_t(\cdot)f_L\|_2^2$ consequently converge
in $L^1(d\mu)$ and form a uniformly integrable family.
Since
\[
 q_{t,L}(z)\mathcal D(u_{t,z,L})\leq2\omega \|aK_t(z)f_L\|_2^2,
\]
Vitali's convergence theorem yields, for every $t>0$,
\[
 \lim_{L\to\infty}\int_\CC
 q_{t,L}(z)\mathcal D(u_{t,z,L})\dd\mu(z)
 =\int_\CC q_t(z)\mathcal D(u_{t,z})\dd\mu(z).
\]
By \eqref{eq:kernel-moments}, these integrals are bounded by
$2\omega e^{-t}\sup_L\cE(f_L)$.
Here the supremum is over the defined truncations and is finite
because $f_L\to f$ in $\Sigma$.
Dominated convergence therefore gives convergence of the integrals
over $(0,\infty)\times\CC$.
The entropy terms converge by Proposition~\ref{prop:entropy-continuity}.
\end{proof}

\subsection{Equality}\label{sec:equality}

\begin{proposition}\label{prop:rigidity}
Suppose that the frame contains at least three distinct projective
directions. For normalized $f\in\Sigma$, the deficit in
\eqref{eq:deficit} vanishes if and only if
$f=e^{\ii\phi}g_\alpha$ for some $\phi\in\RR$ and $\alpha\in\CC$.
\end{proposition}

\begin{proof}
We first examine the covariance consequences of vanishing current
variances. For normalized $u\in\Sigma$, $V(u)=0$ is equivalent to
\[
\mathcal J_u=\langle P\rangle_u p_u
\]
almost everywhere. It follows that
\[
 \Cov_u(Q,P)=\int_\RR(x-\langle Q\rangle_u)\mathcal J_u(x)\dd x=0.
\]
By Cauchy--Schwarz, the integral is absolutely convergent, since
$xu,u'\in L^2$. Applying this to $U_\theta u$, we see that
$V(U_\theta u)=0$ implies
$\Cov_u(R_\theta,R_{\theta+\pi/2})=0$.
Among three distinct projective directions there are two that are
neither parallel nor orthogonal. In coordinates where the first has
angle zero, its covariance condition gives $\Gamma_{12}(u)=0$.
If the second angle is $\theta$, its condition is
\[
 \Gamma_{12}(u)\cos(2\theta)
 +\tfrac12\bigl(\Gamma_{22}(u)-\Gamma_{11}(u)\bigr)\sin(2\theta)=0.
\]
Since $\sin(2\theta)\ne0$, the covariance is a scalar matrix.
For $u\in D(\mathcal N)\subset D(a^2)$, this is equivalent to
\[
 \langle a^2\rangle_u-\langle a\rangle_{u}^2
 =\tfrac12\bigl(\Gamma_{11}(u)-\Gamma_{22}(u)\bigr)
       +\ii\Gamma_{12}(u)=0.
\]

Suppose now that the deficit of $f$ is zero. By
Lemmas~\ref{lem:kernel} and \ref{lem:dissipation},  the
nonnegative integrand in \eqref{eq:deficit} is continuous on
$(0,\infty)\times\CC$.
Since $\dd t\,\dd\mu(z)$ has full support and $q_t(z)>0$,
we have $\mathcal D(u_{t,z})=0$ for every $t>0$ and $z\in\CC$.
All weights are positive, so each current variance vanishes.
The preceding argument gives a scalar covariance matrix for every
conditional state.
By Lemma~\ref{lem:kernel}, these states belong to $D(\mathcal N^k)$
for every $k$, so their $a^2$ moments are well defined.

Fix $t>0$. For $z=x+\ii y$, write
$\partial_z=(\partial_x-\ii\partial_y)/2$.
Graph-norm holomorphy and \eqref{eq:Bargmann-kernel} give
\[
 \partial_z K_t(z)f=\frac{s_t}{r_t}aK_t(z)f,\qquad
 \partial_z^2 K_t(z)f=\left(\frac{s_t}{r_t}\right)^2a^2K_t(z)f.
\]
With the inner product linear in its second entry, differentiation of
$q_t(z)=\langle K_t(z)f,K_t(z)f\rangle$ yields
\[
 \partial_z^2\ln q_t(z)
 =\left(\frac{s_t}{r_t}\right)^2
    \bigl(\langle a^2\rangle_{u_{t,z}}-\langle a\rangle_{u_{t,z}}^2\bigr)=0.
\]
Since $\ln q_t$ is real-valued, this is equivalent to
\[
\partial_{xy}\ln q_t=0,
\qquad
\partial_x^2\ln q_t
=
\partial_y^2\ln q_t .
\]
The first identity gives
$\ln q_t(x+\ii y)=A_t(x)+B_t(y)$ for real functions $A_t$ and $B_t$.
The second gives $A_t''(x)=B_t''(y)$ for all $x,y\in\RR$;
hence both derivatives are constant and equal.
Thus there are  real numbers $\gamma_t,\kappa_t$ and
$\upsilon_t\in\CC$ such that
\[
 \ln q_t(z)=\gamma_t|z|^2+2\operatorname{Re}(\upsilon_tz)+\kappa_t.
\]

Recall that $F=\cB f$. As $t\to\infty$,
\[
 q_t(z)=\int_\CC|F(r_t\zeta+s_tz)|^2\dd\mu(\zeta)
             \longrightarrow|F(z)|^2
\]
locally uniformly. Indeed, for $|z|\leq R$ and $r_t\leq1/2$, the
evaluation bound gives
\[
 |F(r_t\zeta+s_tz)|^2e^{-|\zeta|^2}
 \leq\|F\|_{\mathcal F^2}^2 e^{2R^2}e^{-|\zeta|^2/2}.
\]
The right-hand side is integrable in $\zeta$, uniformly for $z$
in the disk. On bounded $\zeta$-sets, the integrands converge uniformly,
which proves the locally uniform convergence.
Since $F$ is a nonzero entire function, its zeros are isolated.
Choose a closed disk $B$ with nonempty interior on which $F$ has
no zeros, and set $m_B=\min_{z\in B}|F(z)|^2>0$.
For all sufficiently large $t$, local uniform convergence gives
$q_t\geq m_B/2$ on $B$.
The logarithm is Lipschitz on $[m_B/2,\infty)$, so
$\ln q_t\to\ln|F|^2$ uniformly on $B$.
The functions
\[
\gamma|z|^2+2\operatorname{Re}(\upsilon z)+\kappa
\]
form a finite-dimensional closed subspace of $C(B)$.
Thus $\ln|F|^2$ has this form on $B$.
It is harmonic in the interior of $B$, so $\gamma=0$.
For some $\alpha_0\in\CC$, the function $F(z)e^{-\alpha_0z}$
has constant modulus there and is therefore constant.
The identity theorem gives $F(z)=ce^{\alpha_0z}$ on $\CC$,
with $c\ne0$.
Normalization gives $|c|=e^{-|\alpha_0|^2/2}$, and hence
$f=e^{\ii\phi}g_{\alpha_0}$ for some $\phi\in\RR$.
The converse follows from the coherent quadrature densities.
\end{proof}

\begin{remark}
Under the hypotheses of Proposition~\ref{prop:rigidity}, no estimate
of the form
\[
\sum_j\omega_jh_{f}(R_{\theta_j})-\frac \omega 2\ln(\pi e)
\leq C \mathcal D(f)
\]
can hold with a universal finite constant $C$, even for a fixed frame.
Indeed, $U_\theta\varphi_n=e^{-\ii n\theta}\varphi_n$ and the Hermite
functions are real, so $\mathcal D(\varphi_n)=0$ for every $n$.
For $n\geq1$, the entropy deficit is strictly positive by
Proposition~\ref{prop:rigidity}.
\end{remark}

\section{Proof of the main results}\label{sec:classification}

\subsection{The sharp bound and equality cases}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $f\in\Sigma$ be normalized, and write $f=\mathcal U_Tu$ as in
Lemma~\ref{lem:normalization}. Theorem~\ref{thm:deficit} and
\eqref{eq:normalized-entropy} give
\[
 \mathcal S(f)
 \geq\frac{\omega}{2}\ln(\pi e)+\frac12\Phi(M_*)
 =C_*.
\]
The substitution $M=2\Gamma$ identifies this with \eqref{eq:gaussian-minimum}.
By Proposition~\ref{prop:rigidity}, equality holds exactly when
$u$ is coherent. The pure minimizers are therefore
$\mathcal U_Tg_\alpha$, up to a constant phase, and their covariance
is $\Gamma_*=M_*/2$. The characterization of $\Gamma_*$ follows from
the Euler equation in Lemma~\ref{lem:normalization}. Conversely,
strict geodesic convexity implies that any solution of this equation
is the unique minimizer.

For a finite-energy state of infinite rank, take a spectral decomposition
$\rho=\sum_{k\geq1}\pi_k|f_k\rangle\langle f_k|$, where
$\pi_k>0$ and the $f_k$ are orthonormal. Since
\[
 \sum_{k\geq1}\pi_k\cE(f_k)=\Tr(\rho\mathcal N)<\infty,
\]
each $f_k$ belongs to $\Sigma$. Define the normalized spectral truncations
\[
 \rho_n=s_n^{-1}\sum_{k=1}^n\pi_k|f_k\rangle\langle f_k|,
 \qquad
 s_n=\sum_{k=1}^n\pi_k.
\]
They converge to $\rho$ in trace norm, and
\[
 \Tr(\rho_n\mathcal N)
 \leq s_n^{-1}\Tr(\rho\mathcal N).
\]
Thus their energies are uniformly bounded. For every nonzero
$\boldsymbol\ell$, the measurement densities satisfy
\[
 \|p_{\rho_n,\boldsymbol\ell}-p_{\rho,\boldsymbol\ell}\|_1
 \leq\|\rho_n-\rho\|_1\longrightarrow0,
\]
where the norm on the right is the trace norm.
After rotation and scaling, \eqref{eq:density-bound} gives uniform
bounds on these densities and their second moments.
Lemma~\ref{lem:entropy} then yields
$\mathcal S(\rho_n)\to\mathcal S(\rho)$.  Concavity of entropy and the pure-state inequality  give
\[
 \mathcal S(\rho_n)
 \geq s_n^{-1}\sum_{k=1}^n\pi_k\mathcal S(f_k)
 \geq C_*.
\]
Letting $n\rightarrow \infty$, the bound holds for $\rho$.

Suppose that $\rho$ attains the bound and has rank greater than one.
For any positive spectral eigenvalue $\pi_k$, write
\[
 \rho=\pi_k|f_k\rangle\langle f_k|
      +(1-\pi_k)\rho_k^{\mathrm{rem}}.
\]
Here $0<\pi_k<1$, and the normalized remainder
$\rho_k^{\mathrm{rem}}$ has finite energy. Concavity gives
\[
 C_*=\mathcal S(\rho)
 \geq\pi_k\mathcal S(f_k)
      +(1-\pi_k)\mathcal S(\rho_k^{\mathrm{rem}})
 \geq C_*.
\]
Both terms satisfy the lower bound, so $\mathcal S(f_k)=C_*$.
Every spectral vector with positive eigenvalue is therefore a pure
Gaussian minimizer. This contradicts orthogonality, since
\[
 |\langle\mathcal U_Tg_\alpha,\mathcal U_Tg_{\alpha'}\rangle|
 =e^{-|\alpha-\alpha'|^2/2}>0
 \qquad(\alpha,\alpha'\in\CC).
\]
Hence $\rho$ has rank one.
\end{proof}

The same spectral truncation argument extends the weighted-frame
inequality to all finite-energy density operators. When at least
three distinct projective directions occur, the pure-state rigidity
and the preceding orthogonality argument show that equality holds
precisely for coherent states.

\subsection{Parallel directions and boundary weights}
\label{sec:parallel}

Group the indices into parallel classes
$\mathcal P_1,\ldots,\mathcal P_r$. For each class, choose a representative
$j_k\in\mathcal P_k$ and write
$\boldsymbol\ell_j=c_j\boldsymbol\ell_{j_k}$ for
$j\in\mathcal P_k$, with $c_j\ne0$. The scaling law
$h_\rho(cR)=h_\rho(R)+\ln|c|$ gives
\begin{equation}\label{eq:parallel-reduction}
\begin{split}
 \mathcal S(\rho)
 &=\sum_{k=1}^r
   \left(\sum_{j\in\mathcal P_k}\omega_j\right)
   h_\rho(R_{\boldsymbol\ell_{j_k}})\\
 &\quad+\sum_{j=1}^m\omega_j\ln|c_j|.
\end{split}
\end{equation}
Thus parallel directions may be combined by adding their weights.
The additive constant does not affect attainment or the minimizing
states. When $r\geq3$, Theorems~\ref{thm:main} and
\ref{thm:boundary} apply to the representatives with these class weights.

For two nonparallel directions, the sharp uncertainty relation is
\[
 h_\rho(R_{\boldsymbol\ell_i})+h_\rho(R_{\boldsymbol\ell_j})
 \geq\ln(\pi e\,d_{ij}).
\]
For pure states, this follows from the position--momentum relation
\citep{Beckner1975,BBM1975} by a symplectic transformation and scaling.
By \citet[Theorem~1.5(b)]{OzaydinPrzebinda2004}, equality holds
precisely for pure Gaussian states whose covariance satisfies
\[
 \boldsymbol\ell_i\Gamma\boldsymbol\ell_j^\top=0,
 \qquad
 \det\Gamma=\frac14.
\]
The integrability hypotheses of that theorem hold on $\Sigma$:
weighted Cauchy--Schwarz gives
\[
 \|f\|_1^2
 \leq\pi\bigl(\|f\|_2^2+\|Qf\|_2^2\bigr),
\]
and the same estimate for the Fourier transform uses $Pf\in L^2$.
Metaplectic transformations preserve $\Sigma$.
The bound extends to mixed states by concavity and spectral truncation.
Any two pure Gaussian wavefunctions have nonzero inner product,
as follows from Gaussian integration. Therefore, the spectral argument above
 excludes mixed equality states, even though the Gaussian
minimizers here may have different covariances.

When $r=1$, squeezing in the single direction gives
$\inf_\rho\mathcal S(\rho)=-\infty$.
When $r=2$, the infimum is finite exactly when
\[
 \sum_{j\in\mathcal P_1}\omega_j
 =\sum_{j\in\mathcal P_2}\omega_j
 =\frac{\omega}{2}.
\]
In that case,
\[
 \inf_\rho\mathcal S(\rho)
 =\frac{\omega}{2}\ln(\pi e\,d_{j_1j_2})
  +\sum_{j=1}^m\omega_j\ln|c_j|,
\]
and the minimizers are precisely the pure Gaussian states with
arbitrary mean and covariance satisfying
\[
 \boldsymbol\ell_{j_1}\Gamma\boldsymbol\ell_{j_2}^\top=0,
 \qquad
 \det\Gamma=\frac14.
\]
The finite value follows from the two-quadrature relation;
unequal class weights give $-\infty$ by the squeezing calculation below.
For a weighted unit frame supported on two projective directions,
\eqref{eq:frame} forces the directions to be perpendicular and
their total weights to agree.

\begin{proof}[Proof of Theorem~\ref{thm:boundary}]
Relabel the distinguished direction as $\boldsymbol\ell_1$.
Suppose first that $\omega_1=\omega/2$. Then
\[
 \mathcal S(\rho)=\sum_{j=2}^m\omega_j
 \bigl[h_\rho(R_{\boldsymbol\ell_1})
       +h_\rho(R_{\boldsymbol\ell_j})\bigr],
\]
so the two-quadrature relation gives the stated lower bound.
If it were attained, equality would hold for every pair
$(R_{\boldsymbol\ell_1},R_{\boldsymbol\ell_j})$.
The state would be a pure Gaussian with covariance $\Gamma$ satisfying
\[
 \boldsymbol\ell_1\Gamma\boldsymbol\ell_j^\top=0
 \qquad(j=2,\ldots,m).
\]
The kernel of the nonzero row $\boldsymbol\ell_1\Gamma$ is
one-dimensional and cannot contain both
$\boldsymbol\ell_2^\top$ and $\boldsymbol\ell_3^\top$.
Thus the infimum is not attained.

Choose $T\in\operatorname{SL}(2,\RR)$ such that
$\boldsymbol\ell_1T=(1,0)$, and write
$\boldsymbol\ell_jT=(\xi_j,\eta_j)$ for $j\geq2$.
Since $\det T=1$, we have $|\eta_j|=d_{1j}>0$.
For $\varepsilon>0$, let $u_\varepsilon$ be the centered pure
Gaussian with covariance
$\operatorname{diag}(\varepsilon^2,\varepsilon^{-2})/2$, and set
$f_\varepsilon=\mathcal U_Tu_\varepsilon$.
The Gaussian entropy formula gives
\[
\begin{split}
 \mathcal S(f_\varepsilon)
 &=\frac{\omega}{2}\ln(\pi e)
   +(2\omega_1-\omega)\ln\varepsilon\\
 &\quad+\frac12\sum_{j=2}^m\omega_j
   \ln(\eta_j^2+\xi_j^2\varepsilon^4).
\end{split}
\]
Each $f_\varepsilon$ has finite energy. As $\varepsilon\downarrow0$,
this tends to
$\sum_{j=2}^m\omega_j\ln(\pi e\,d_{1j})$ when
$\omega_1=\omega/2$, and to $-\infty$ when $\omega_1>\omega/2$.
\end{proof}

The critical weight is also the threshold at which the coercivity
estimate in Lemma~\ref{lem:normalization} ceases to force
$\Phi$ to infinity.

\subsection{Compactness of near-minimizers}\label{sec:stability}

Let $\mathcal C=\{e^{\ii\phi}g_\alpha:\phi\in\RR,\ \alpha\in\CC\}$
be the set of coherent wavefunctions, including constant phases, and put
\[
 d_{\mathcal C}(f)=\inf_{g\in\mathcal C}\|f-g\|_2.
\]

\begin{corollary}\label{cor:stability}
Fix unit directions and positive weights satisfying \eqref{eq:frame},
with at least three distinct projective directions.
Let $f_n\in\Sigma$ be normalized and suppose that
$\sup_n\nu(f_n)<\infty$. If
\[
 \sum_{j=1}^m\omega_jh_{f_n}(R_{\theta_j})
 -\frac{\omega}{2}\ln(\pi e)\longrightarrow0,
\]
then $d_{\mathcal C}(f_n)\to0$.
\end{corollary}

\begin{proof}
For $q,p\in\RR$,  the Weyl displacement is defined by
\[
 (\mathcal W_{q,p}f)(x)=e^{\ii p(x-q/2)}f(x-q).
\]
It preserves $\Sigma$ and shifts the position and momentum means
by $q$ and $p$, respectively. Every quadrature density is translated,
so its entropy is unchanged. Moreover, $\mathcal W_{q,p}$ maps
$\mathcal C$ onto itself and preserves $d_{\mathcal C}$ and $\nu$.
Displace each $f_n$ to obtain a centered vector $\widetilde f_n$.
Then
\[
 \langle a\rangle_{\widetilde f_n}=0,
 \qquad
 \cE(\widetilde f_n)=\nu(f_n).
\]
The uniform Hermite tail bound
\[
 \sum_{k>L}|\langle\varphi_k,\widetilde f_n\rangle|^2
 \leq\frac{\cE(\widetilde f_n)}{L+1}
\]
yields relative compactness of $(\widetilde f_n)$ in $L^2$.

Let $\widetilde f_{n_k}\to f$ in $L^2$.
Proposition~\ref{prop:entropy-continuity} gives
$f\in\Sigma$, $\|f\|_2=1$, and convergence of each quadrature entropy.
Since displacements preserve these entropies, $f$ has zero deficit.
Proposition~\ref{prop:rigidity} therefore gives $f\in\mathcal C$.
If $d_{\mathcal C}(f_n)$ did not tend to zero, a subsequence on which
it is bounded below by a positive constant would have a further
subsequence with $\widetilde f_{n_k}\to f\in\mathcal C$. But
\[
 d_{\mathcal C}(f_{n_k})
 =d_{\mathcal C}(\widetilde f_{n_k})
 \leq\|\widetilde f_{n_k}-f\|_2\longrightarrow0,
\]
a contradiction.
\end{proof}

For a near-minimizing sequence $(f_n)$ in Theorem~\ref{thm:main},
apply the corollary to $u_n=\mathcal U_T^{-1}f_n$.
If $\sup_n\nu(u_n)<\infty$, the $L^2$ distance from $f_n$ to the
pure Gaussian minimizers with covariance $\Gamma_*$ tends to zero.
The argument yields qualitative compactness but does not provide a convergence rate.

\section{Explicit constants and applications}\label{sec:constants}

\subsection{Three quadratures}

For three directions, the tight-frame identity determines the minimizing
variances explicitly. Put $\beta_j=2\omega_j/\omega$, so that
$\sum_j\beta_j=2$.

\begin{corollary}\label{cor:triple}
Let $m=3$, let the directions be pairwise nonparallel, and suppose
that the positive weights satisfy strict balance. Define
$\delta_i=1-\beta_i>0$ for $i=1,2,3$. Then
\begin{equation}\label{eq:triple-variance}
\boldsymbol{\ell}_i\Gamma_*\boldsymbol{\ell}_i^\top
=
\frac{d_{ij}d_{ik}}{d_{jk}}\,
\frac{\omega_i}{\omega}
\sqrt{\frac{\delta_i}{\delta_j\delta_k}},
\qquad
\{i,j,k\}=\{1,2,3\}.
\end{equation}
If $\omega_1=\omega_2=\omega_3=1$, every density operator $\rho$ with
$\Tr(\rho\mathcal N)<\infty$ satisfies
\begin{equation}\label{eq:triple}
\sum_{i=1}^3h_\rho(R_{\boldsymbol{\ell}_i})
\geq
\frac32\ln\!\left(\frac{2\pi e}{\sqrt3}\right)
+\frac12\ln(d_{12}d_{23}d_{31}),
\end{equation}
with equality precisely for the displaced pure Gaussian states whose
covariance satisfies
\[
\boldsymbol{\ell}_i\Gamma_*\boldsymbol{\ell}_i^\top
=
\frac{d_{ij}d_{ik}}{\sqrt3\,d_{jk}}.
\]
\end{corollary}

\begin{proof}
We use the normalized vectors from Lemma~\ref{lem:normalization}.
The $3\times2$ matrix whose $i$th row is
$\sqrt{\beta_i}\boldsymbol v_i$ has orthonormal columns.
Let $\boldsymbol n=(n_1,n_2,n_3)^\top$ be a unit vector
orthogonal to its range. The projection onto the range is
$I_3-\boldsymbol n\boldsymbol n^\top$, where $I_3$ is the
$3\times3$ identity matrix. Its diagonal gives
$n_i^2=\delta_i$. The squared minor obtained by deleting row $k$
is $n_k^2$, whence
\[
 |\det(\boldsymbol v_i,\boldsymbol v_j)|^2
 =\frac{\delta_k}{\beta_i\beta_j},
 \qquad \{i,j,k\}=\{1,2,3\}.
\]
Since
$d_{ij}=\lambda_i\lambda_j|\det(\boldsymbol v_i,\boldsymbol v_j)|$,
elimination gives
\[
 \lambda_i^2
 =\frac{d_{ij}d_{ik}}{d_{jk}}\,
  \beta_i\sqrt{\frac{\delta_i}{\delta_j\delta_k}}.
\]
Since $\Gamma_*=\frac12M_*$, we have
\[
 \boldsymbol{\ell}_i\Gamma_*\boldsymbol{\ell}_i^\top
 =\frac12\lambda_i^2,
\]
which yields \eqref{eq:triple-variance}.
These three variances determine $\Gamma_*$, since a nonzero
homogeneous quadratic form cannot vanish on three distinct
real projective lines.
For $\omega_1=\omega_2=\omega_3=1$, we have $\delta_i=1/3$,
and substitution into \eqref{eq:gaussian-minimum} yields
\eqref{eq:triple}.
\end{proof}

\begin{remark}
For every triple of pairwise nonparallel directions with unit weights,
the right side of \eqref{eq:triple} exceeds one half of the sum
of the three pairwise bounds by $\frac34\ln(4/3)$.
\end{remark}

\begin{remark}
Take $\omega_1=\omega_2=\omega_3=1$.
For the three unit directions at angles $0,\pi/3,2\pi/3$ (equivalently $0, 2\pi/3, 4\pi/3$),
we have $d_{ij}=\sqrt3/2$ for $i\ne j$, and
\eqref{eq:triple-variance} gives
\[
 \boldsymbol{\ell}_i\Gamma_*\boldsymbol{\ell}_i^\top=\frac12
 \qquad(i=1,2,3).
\]
Thus $\Gamma_*=\frac12I_2$ and
\[
 \sum_{i=1}^3h_\rho(R_{\boldsymbol{\ell}_i})
 \geq\frac32\ln(\pi e),
\]
with equality exactly for coherent states.

For the three quadratures $Q,P,-Q-P$, one obtains
\[
 h_\rho(Q)+h_\rho(P)+h_\rho(-Q-P)
 \geq\frac32\ln\!\left(\frac{2\pi e}{\sqrt3}\right).
\]
The minimizing covariance is
\[
 \Gamma_*=
 \frac1{\sqrt3}
 \begin{pmatrix}
 1&-1/2\\
 -1/2&1
 \end{pmatrix}.
\]
The last inequality proves the conjecture in
\citet[Sec.~VI]{KW2014} for every finite-energy state, with the complete
equality characterization supplied by Corollary~\ref{cor:triple}.
\end{remark}

\subsection{Multiple-quadrature conjectures}\label{sec:conjectures}

For $m\geq3$ equally spaced quadratures on the full circle,
\citet[Eq.~(72)]{KW2018} conjectured the bound
\begin{equation}\label{eq:regular-conjecture}
 \sum_{j=0}^{m-1}h_\rho(R_{2\pi j/m})
 \geq\frac m2\ln(\pi e).
\end{equation}
This is also Conjecture~4 of \citet{HertzCerf2019}.
Since $\sum_{j=0}^{m-1}e^{4\pi\ii j/m}=0$, these unit directions
satisfy the frame identity \eqref{eq:frame} with equal weights.
The weighted-frame inequality therefore proves
\eqref{eq:regular-conjecture} for every finite-energy state.
Parallel directions are combined when $m$ is even.
Equality holds exactly for coherent states unless $m=4$.
In that case, only two projective directions remain, and the
equality states are the displaced pure Gaussians with
$\Gamma_{12}=0$ and $\det\Gamma=1/4$.

For equally spaced projective directions, the identity
$\sum_{j=0}^{m-1}e^{2\pi\ii j/m}=0$ similarly gives
\[
 \sum_{j=0}^{m-1}h_\rho(R_{j\pi/m})
 \geq\frac m2\ln(\pi e),
 \qquad m\geq3.
\]
Here equality holds precisely for coherent states.

For arbitrary quadratures, Conjecture~3 of
\citet[Eq.~(106)]{HertzCerf2019} proposes, in our notation,
\begin{equation}\label{eq:HC-conjecture}
 \sum_{j=1}^m h_\rho(R_{\boldsymbol{\ell}_j})
 \geq\frac m2\ln\!\left(
       \frac{2\pi e}{m}\sqrt{\sum_{i<j}d_{ij}^2}\right).
\end{equation}
The following example shows that this bound fails even for three
unit directions.

\begin{proposition}\label{prop:counterexample}
The quadratures $Q$, $P$, and $(Q+P)/\sqrt2$ violate
\eqref{eq:HC-conjecture} in the centered pure Gaussian state
with covariance
\[
 \Gamma_0=\frac1{\sqrt3}
 \begin{pmatrix}1&-1/2\\-1/2&1\end{pmatrix}.
\]
\end{proposition}

\begin{proof}
The matrix $\Gamma_0$ is positive definite with determinant $1/4$,
so it defines a finite-energy pure Gaussian state.
The three variances are $1/\sqrt3$, $1/\sqrt3$, and
$1/(2\sqrt3)$, respectively, whereas $\sum_{i<j}d_{ij}^2=2$.
The entropy sum is
\[
 \frac32\ln(2\pi e)-\frac34\ln3-\frac12\ln2
 =\frac32\ln\!\left(\frac{2\pi e\sqrt2}{3}\right)
  +\frac14\ln\!\left(\frac{27}{32}\right).
\]
Since $27/32<1$, this is strictly smaller than the conjectured
lower bound.
\end{proof}

\subsection{The Brascamp--Lieb formulation}\label{sec:BL}

Throughout this subsection, assume that $m\geq3$ and that the
nonzero directions $\boldsymbol\ell_1,\ldots,\boldsymbol\ell_m$
are pairwise nonparallel. Set $\beta_j=2\omega_j/\omega$, so that
$\sum_{j=1}^m\beta_j=2$.
Let $\mathfrak b$ denote the logarithm of the optimal constant in
\[
 \int_{\RR^2}
 \prod_{j=1}^m
 b_j(\boldsymbol{\ell}_j\boldsymbol x)^{\beta_j}
 \dd\boldsymbol x
 \leq e^{\mathfrak b}
 \prod_{j=1}^m
 \left(\int_\RR b_j\right)^{\beta_j},
\]
where the $b_j$ are nonnegative integrable functions.
The Gaussian variational formula \citep{Lieb1990,BCCT2008} is
\[
 \mathfrak b
 =\frac12\sup_{G=G^\top>0}
 \left[
 \ln\det G
 -\sum_j\beta_j
  \ln(\boldsymbol{\ell}_jG\boldsymbol{\ell}_j^\top)
 \right].
\]
Here $G$ ranges over positive definite $2\times2$ matrices.

When $\mathfrak b<\infty$, the entropy duality of
\citet[Theorem~2.1]{CarlenCorderoErausquin2009} characterizes
the same constant by
\[
 \sum_j\beta_jh(p_j)-h(p)\geq-\mathfrak b,
\]
where $p$ is a probability density on $\RR^2$ and $p_j$ is its
pushforward under
$\boldsymbol x\mapsto\boldsymbol{\ell}_j\boldsymbol x$,
whenever the entropies are finite.
Here $h(p)=-\int_{\RR^2}p\ln p$ uses planar Lebesgue measure.
This is an inequality for marginals of one classical density;
it does not by itself give the quantum quadrature bound.

The Brascamp--Lieb dimension condition requires
\[
 \dim E\leq\sum_j\beta_j\dim(\boldsymbol{\ell}_jE)
 \quad\hbox{for every linear subspace }E\subseteq\RR^2
\]
\citep{BCCT2008}.
For $E=\ker\boldsymbol{\ell}_k$, the nonparallel directions
reduce this condition to $1\leq2-\beta_k$.
Every other line has nonzero image under all $\boldsymbol{\ell}_j$,
and the two-dimensional condition is precisely $\sum_j\beta_j=2$.
Thus $\mathfrak b<\infty$ exactly when $\beta_j\leq1$ for all $j$.
The strictly balanced exponents form the relative interior of this
finiteness region in the hyperplane $\sum_j\beta_j=2$.
Assume henceforth that $\beta_j\leq1$ for all $j$.

The Gaussian variational expression is invariant under scalar
multiplication of $G$. Restricting to $\det G=1$ and comparing
with $\Phi$ gives
\[
 C_*=\frac{\omega}{2}\bigl[\ln(\pi e)-\mathfrak b\bigr]
\]
in the strictly balanced case.
At criticality, $\max_j\beta_j=1$, the same expression gives
the infimum in Theorem~\ref{thm:boundary}, which is not attained.

\citet[Theorem~1]{DePalmaTrevisan2024} use the reference measure
$dx/\sqrt{2\pi}$ for scalar outputs.
The density relative to this measure is
$\sqrt{2\pi}\,p_{\rho,\boldsymbol{\ell}}$, and its entropy is
$h_\rho(R_{\boldsymbol{\ell}})-\tfrac12\ln(2\pi)$.
The classical Brascamp--Lieb constant is unchanged by this conversion:
the factor $(2\pi)^{-1}$ from the two-dimensional source measure
cancels the output factor $(2\pi)^{-\sum_j\beta_j/2}$.

For a finite-energy state $\rho$, write
$S_{\mathrm{vN}}(\rho)=-\Tr(\rho\ln\rho)$ for its von Neumann entropy.
Taking the memory system to be trivial, their theorem gives
\[
 \sum_j\beta_jh_\rho(R_{\boldsymbol{\ell}_j})
 \geq S_{\mathrm{vN}}(\rho)+\ln(2\pi)-\mathfrak b.
\]
Theorems~\ref{thm:main} and \ref{thm:boundary} give the
state-independent bound
\[
 \sum_j\beta_jh_\rho(R_{\boldsymbol{\ell}_j})
 \geq\ln(\pi e)-\mathfrak b.
\]
For pure inputs, our bound improves the constant in the bosonic
entropy-difference inequality by $\ln(e/2)$.
The entropy-dependent bound is stronger when
$S_{\mathrm{vN}}(\rho)>\ln(e/2)$.

\appendix

\section{Finite energy and entropy continuity}\label{sec:analysis}

\begin{lemma}\label{lem:entropy}
Suppose that probability densities $p_n\to p$ in $L^1(\RR)$ have a
common finite upper bound and uniformly bounded second moments.
Then their entropies $h(p_n)$ and $h(p)$ are finite, and
$h(p_n)\to h(p)$.
\end{lemma}

\begin{proof}
Let $K_\infty\geq1$ be a common upper bound for the densities
$p_n$, and let
\[
\int_\RR x^2p_n(x)\dd x\leq K_2
\]
for all $n$. Since $p_n\to p$ in $L^1(\RR)$, a subsequence converges
to $p$ almost everywhere. Hence
\[
0\leq p\leq K_\infty
\]
almost everywhere, and Fatou's lemma gives
\[
\int_\RR x^2p(x)\dd x\leq K_2.
\]
Thus $p$ satisfies the same bounds as the $p_n$.

Let $q$ be any probability density satisfying
\[
0\leq q\leq K_\infty,
\qquad
\int_\RR x^2q(x)\dd x\leq K_2.
\]
Since
\[
-t\ln t\leq\frac1e,\qquad t\geq0,
\]
we obtain on the set $\{q\leq1\}$,
\begin{equation*}
\begin{split}
-q\ln q
&=
q\ln(1+x^2)-q\ln\bigl(q(1+x^2)\bigr)\\
&\leq
q\ln(1+x^2)+\frac1{e(1+x^2)}.
\end{split}
\end{equation*}
On $\{q>1\}$,
\[
0\leq q\ln q\leq q\ln K_\infty.
\]
Consequently, for $R\geq1$,
\begin{align*}
\int_{|x|>R}|q\ln q|\dd x
&\leq
\int_{|x|>R}q(x)\ln(1+x^2)\dd x\\
&\quad
+\ln K_\infty\int_{|x|>R}q(x)\dd x
+\frac1e\int_{|x|>R}\frac{\dd x}{1+x^2}.
\end{align*}
The function
\[
r\longmapsto\frac{\ln(1+r^2)}{r^2}
\]
is decreasing on $(0,\infty)$. Hence
\[
\int_{|x|>R}q(x)\ln(1+x^2)\dd x
\leq
\frac{\ln(1+R^2)}{R^2}
\int_{|x|>R}x^2q(x)\dd x
\leq
K_2\frac{\ln(1+R^2)}{R^2}.
\]
Also,
\[
\int_{|x|>R}q(x)\dd x
\leq
\frac1{R^2}\int_\RR x^2q(x)\dd x
\leq
\frac{K_2}{R^2},
\]
and
\[
\int_{|x|>R}\frac{\dd x}{1+x^2}
\leq\frac2R.
\]
Combining these estimates, we obtain
\[
\int_{|x|>R}|q\ln q|\dd x
\leq
K_2\frac{\ln(1+R^2)}{R^2}
+\frac{K_2\ln K_\infty}{R^2}
+\frac2{eR}.
\]
The right-hand side tends to zero as $R\to\infty$ uniformly for
$p,p_1,p_2,\ldots$. In particular, all these entropies are finite.

It remains to prove convergence. Fix $R>0$ and set
\[
\phi(y)=y\ln y,\qquad \phi(0)=0.
\]
The function $\phi$ is continuous and bounded on
$[0,K_\infty]$. Since $p_n\to p$ in $L^1(\RR)$, we have
$p_n\to p$ in measure on $[-R,R]$, and hence
\[
\phi(p_n)\longrightarrow\phi(p)
\]
in measure there. The functions $\phi(p_n)$ are uniformly bounded,
and $[-R,R]$ has finite measure, so
\[
\int_{-R}^R\phi(p_n(x))\dd x
\longrightarrow
\int_{-R}^R\phi(p(x))\dd x.
\]
Combining this local convergence with the uniform tail estimate
above gives
\[
\int_\RR p_n\ln p_n\dd x
\longrightarrow
\int_\RR p\ln p\dd x.
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:entropy-continuity}]

Let
\[
\rho=\sum_k\pi_k|f_k\rangle\langle f_k|
\]
be the spectral decomposition of a finite-energy density operator
over its positive eigenvalues. Tonelli's theorem gives
$f_k\in\Sigma$ for every $k$ and
\[
\sum_k\pi_k\cE(f_k)=\Tr(\rho \mathcal N).
\]
The measurement density of $R_\theta$ is
\[
p_{\rho,\theta}(x)
=\sum_k\pi_k|U_\theta f_k(x)|^2.
\]
The Sobolev estimate
\[
\|u\|_\infty^2\leq2\|u\|_2\|u'\|_2,
\qquad u\in H^1(\RR),
\]
together with Cauchy--Schwarz and \eqref{eq:energy-form}, yields
\[
\begin{split}
\|p_{\rho,\theta}\|_\infty
&\leq
2\sum_k\pi_k\|PU_\theta f_k\|_2\\
&\leq
2\left(\sum_k\pi_k\|PU_\theta f_k\|_2^2\right)^{1/2}\\
&\leq
2\sqrt{2\Tr(\rho \mathcal N)+1}.
\end{split}
\]
The second moment satisfies
\[
\int_\RR x^2p_{\rho,\theta}(x)\dd x
=\sum_k\pi_k\|QU_\theta f_k\|_2^2
\leq2\Tr(\rho \mathcal N)+1.
\]
Thus
\begin{equation}\label{eq:density-bound}
\|p_{\rho,\theta}\|_\infty
\leq2\sqrt{2\Tr(\rho \mathcal N)+1},
\qquad
\int_\RR x^2p_{\rho,\theta}(x)\dd x
\leq2\Tr(\rho \mathcal N)+1.
\end{equation}
Lemma~\ref{lem:entropy} shows that $h_\rho(R_\theta)$ is finite.
Every nonzero linear quadrature is a nonzero scalar multiple of
some $R_\theta$, so the same holds for $h_\rho(R_{\boldsymbol{\ell}})$.

Suppose that normalized vectors $f_n\in\Sigma$ satisfy
\[
f_n\longrightarrow f\quad\text{in }L^2(\RR),
\qquad
\sup_n\cE(f_n)<\infty.
\]
Then $\|f\|_2=1$, and lower semicontinuity of the oscillator form
gives $f\in\Sigma$. The measurement densities converge in
$L^1(\RR)$, since
\[
\bigl\||U_\theta f_n|^2-|U_\theta f|^2\bigr\|_1
\leq2\|f_n-f\|_2\longrightarrow0.
\]
By \eqref{eq:density-bound} and Lemma~\ref{lem:entropy},
\[
h_{f_n}(R_\theta)\longrightarrow h_{f}(R_\theta)
\]
for every $\theta$. In particular, quadrature entropies are
continuous on normalized vectors in $\Sigma$ with respect to the
form norm.

\end{proof}

\end{document}